\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Polygonal helices with prescribed lengths]{Local rigidity of the optimal polygonal helix on fine meshes of bounded length ratio}
\begin{abstract}
Consider polygonal paths in space with prescribed step
lengths of bounded largest to smallest ratio. We prove
a local sharp bound for actual hull volume, uniform as
the number of steps grows. In a fixed neighborhood in
step directions of the signed maximizing polygon, the
only equality case is that polygon up to isometry.
Consequently any sequence of optimal endpoint trees
with such lengths converging to the one-turn helix
consists eventually of strictly convex polygonal paths.
The proof compares discrete projected envelopes with
the inscribed polygon itself, including perturbations
smaller than a mesh interval.
\end{abstract}
\maketitle

\section{Statement and scope}
Use $W$ for six times spatial hull volume. For ordered
lengths $l_i>0$ of sum one let $H_l$ be the maximizing
polygon for the signed sum of increasing step determinants
in \cite{Arc}. Its increasing step determinants are
strictly positive. Its $W$ is the signed maximum and
is independent of the order of the lengths.
\begin{theorem}\label{result}
For each $B<\infty$ there are $\epsilon>0$ and $n_0$
such that if $n\ge n_0$ and $\max l_i/\min l_i\le B$,
every path of these ordered step lengths whose forward
unit directions are within $\epsilon$ of the corresponding
ones of $H_l$ after a common orthogonal map satisfies
\[
                       W\le W(H_l)
\]
with equality only for a congruent labelled path.
\end{theorem}
\begin{corollary}\label{limit}
Let $n\to\infty$ with the same ratio bound. Suppose
maximizing endpoint trees for the prescribed spatial
segments converge in Hausdorff distance, after isometries,
to the unit-length one-turn helix of pitch angle
$\arcsin(1/\sqrt3)$. Then eventually every tree in the
sequence is $H_l$ for the order along its path, up to
isometry. The same holds for optimizers restricted to
paths with arbitrary order.
\end{corollary}
This gives a conditional reduction for the spatial case
of Gori's question in \cite{K}.  The continuous
local bound in \cite{Local} alone has a discretization
error even at $H_l$. We use its two ruling surfaces and
mixed area argument with an exact discrete reference.

\section{A clock on the polygon}
Set $T=2\pi$, $P(t)=(\cos t-1,\sin t)$, $U=P'$,
$W_0=P''$. Use partitions $0=t_0<\cdots<t_n=T$
with lengths $d_i=t_{i+1}-t_i$, mesh $h\to0$ and
$d_i\ge c h$ for some fixed $c>0$. Let $\lambda>0$
satisfy $\sum 2\arctan(d_i/\lambda)=T$. Write
\[
 \theta_0=0,\quad \theta_{i+1}-\theta_i=2\arctan(d_i/\lambda),
 \qquad P_h(t_i)=P(\theta_i)
\]
with linear interpolation. Then $\lambda=2+O(h^2)$
by expansion on a fixed neighborhood of two and
monotonicity. In particular the angular increments are
$d_i(1+O(h^2))$. Define $b_h>0$ by
$2Tb_h^2=\int|P_h'|^2$, so $b_h\to1/\sqrt2$.
Use height coordinates $(X,z)$ with physical height
$b_h z$. Put $r_h=(P_h,t)$ and
\[
 E(X,z)=\int_0^T(|X'|^2+b_h^2 z'^2),\quad
 S(X)=T\int_0^T\det(X,X'),\quad {\mathcal V}=W/b_h.
\]

For the weights $r_i$ of \cite{Arc}, take
$d_i=T r_i^2/\|r\|^2$. Indeed the recurrence there
makes the planar steps proportional, up to rotation,
to consecutive unit circle differences, with axial
increments proportional to $r_i^2$. The equal row
norms after dividing columns by $r_i$ give precisely
$b_h$ after a similarity. Moreover $r_i^2/\|r\|\le l_i$
from the axial row and $\|r\|\ge1/\sqrt3$ from
$\sum l_i^2/r_i^2=3$. Thus $h\to0$ for fine length
lists. The physical speeds of $r_h$ tend uniformly to
$\sqrt{3/2}$, giving $d_i/l_i\to T$ uniformly after
length normalization. This gives the asserted mesh
comparability. It also shows that the directions of
$H_l$ converge uniformly to the corresponding helix
tangents in normalized arclength. Hence \cite{Fine}
and Theorem~\ref{result} imply Corollary~\ref{limit},
since $H_l$ is itself a competitor.

For paths linear on these intervals with endpoints
$(0,0),(0,T)$, $S$ is the signed determinant sum in
height coordinates by telescoping. Write $E_0=3Tb_h^2$,
$S_0=S(P_h)$, $\kappa=\lambda/2$. Elementary circle
geometry gives
\[
 S_0=2T^2\kappa b_h^2,\qquad
 S'(P_h)f=2T\kappa\int P_h'\cdot f'
\]
for polygonal $f$ vanishing at the ends. Indeed each
unit circle chord has midpoint equal to the clockwise
quarter turn of its velocity times $\kappa$. Integrate
by parts in the signed area variation, using that $f'$
is constant on each interval. The same identity without
the factor two gives the value since the planar path
closes.

\section{Deficit and weak limits}
We prove that for all sufficiently fine such meshes and
all sufficiently small piecewise $W^{1,\infty}$ perturbations
$(X,z)=r_h+(f,d)$ continuous and linear on the mesh,
with the same endpoints,
\begin{equation}\label{target}
              {\mathcal V}(X,z)\le S_0(E(X,z)/E_0)^{3/2}
\end{equation}
with equality only up to axial rotation. Align the
chord of a candidate in Theorem~\ref{result} by a
similarity with that of $r_h$. Along any contradicting
sequence with direction errors tending to zero this
gives precisely such small perturbations, since the
reference speeds are uniformly bounded and the reference
chord has length bounded below. The ratio in
\eqref{target} accounts for the similarity since
the original ordered lengths fix the energy. A small
axial rotation imposes $\int f\cdot JP_h=0$, where $J$
is the positive quarter turn.

Suppose then there are violations, including nontrivial
equalities. Write $\eta^2=\int(|f'|^2+|d'|^2)>0$,
$F_j=(f,d)/\eta$. Take uniform and weak $H^1$ limits
$F_j\to F$ and a weak measure limit $\nu$ of $|F_j'|^2dt$.
For $Z=(Y,w)$ put
\[
\begin{aligned} A(Z)&=\int (|Y'|^2+w'^2/2),\\
 Q(Z)&=A(Z)-\int\det(Y,Y')+\frac{2}{3T}
                          \left(\int U\cdot Y'\right)^2 .\end{aligned}
\]
Expansion using the two exact identities above gives
\[
 \frac{S_0(E/E_0)^{3/2}-S(X)}{T\eta^2}
                =Q(F)+A(F_j-F)+o(1).
\]
Indeed the linear energy term is $2\int P_h'\cdot f'$,
and the coefficient of its square after dividing by
$T$ is $3S_0/(8TE_0^2)\to1/(6T)$. The area term passes
by strong-weak convergence. By the periodic Wirtinger
inequality after subtracting the planar mean and by
Cauchy--Schwarz, $\int\det(Y,Y')\le\int|Y'|^2$.
Equality requires a positively rotating first harmonic
plus a constant, or a constant. Thus $Q(F)=0$ requires
the axial part zero and the planar part a combination
of $P,JP$, using zero endpoints. The square removes
$P$ and the rotation condition removes $JP$.
It suffices to prove
\begin{equation}\label{goal}
 \limsup_j\left(\frac{{\mathcal V}(X,z)-S(X)}{T\eta^2}
                       -\tfrac34 A(F_j-F)\right)\le0 ,
\end{equation}
since then $F=0$ and $A(F_j)\to0$, impossible.

\section{Reference fans and their projections}
Fix $\sigma>0$ small and a smooth three-vector field
$G$ compactly supported in $(0,T)$ with $\|G'\|_2\le2$.
Let $I_h$ denote linear interpolation on the mesh and set
\[
 R=r_h+\eta I_hG,\qquad g=(X,z)-R,\qquad
 \zeta=\|g\|_\infty,\qquad m(t)={\mathcal M}(|g'|)(t)
\]
using the uncentered interval maximal function.
Then $\|m\|_2=O(\eta)$ by the maximal inequality,
$\|m\|_\infty=o(1)$ and
$|g(s)-g(t)|\le m(t)|s-t|$. We take limits first in
$j$, then $G\to F$ in $H^1_0$, then $\sigma\downarrow0$.
As in \cite{Local}, errors
\begin{equation}\label{err}
 O_\sigma(\zeta^2+\eta\zeta)+o_{\sigma,G}(\eta^2)
\end{equation}
are negligible after dividing by $\eta^2$ in these
limits. Constants may depend on mesh comparability.
Bounds independent of $G$ below are for all sufficiently
large $j$ depending on $G$.

The reference step velocities divided by their height
components form a strictly convex cyclically ordered
polygon in the horizontal plane. Before adding the field
these points are rotated side midpoints of the inscribed
circle polygon times $1/\kappa$. The edges between
successive midpoints are half the chords skipping one
vertex. Thus their lengths are comparable to $h$ and
successive turning angles are half the sum of two angular
increments, also comparable to $h$. Adding the field
changes successive differences by $O_G(\eta h)$, but
for control of turns one needs their directions more
precisely. We detail this step.

Write $v_i$ for the original planar velocities, $a_i$
and $b_i^*$ for the planar and height averages of $G'$
on an interval. The transformed points are
$(v_i+\eta a_i)/(1+\eta b_i^*)$. At a common knot $t_i$
the original difference divided by $(d_{i-1}+d_i)/2$
is $P''(t_i)+O(h)$ by the angular estimates. The same
divided difference for the field averages is
$G''(t_i)+O_G(h)$ by Taylor expansion. Consequently the
change of the direction angle of each edge is
$\eta L_\eta(t_i)+O_G(\eta h)$ for a uniformly smooth
function $L_\eta$: explicitly take the angle change
from $P''$ to the derivative of
$(P'+\eta G_{\rm hor}')/(1+\eta G_3')$.
This follows by the difference quotient rule and smooth
dependence of angle away from zero, subtracting its
value at $\eta=0$. The same estimate holds cyclically
since the field vanishes near the ends. Hence the change
of each turn is $O_G(\eta h)$. The lifted edge angles
still increase through exactly one turn, proving the
claim by the supporting line test.

All increasing step triples are therefore positive, and
so are increasing affine four-vertex determinants by
summing over disjoint consecutive blocks. The boundary
triangles are precisely the two fans from the endpoints:
the four-point test places all other vertices on one
side of each fan triangle and these triangles exhaust
the boundary by the polyhedral face count. The signed
volume is $S(R_{\rm hor})$ by the fan sum. Use
\[
 Y=e+\alpha(R(t)-e),\quad 0<\alpha<1,\qquad
 n_e=\pm(R(t)-e)\times R'(t),\quad N=n_e/|n_e|
\]
with the outward sign, $e$ either endpoint. Omit the
interval adjacent to that apex, which gives zero area.
Then $dA=\alpha|n_e|\,d\alpha\,dt$. Let $O$ be a fixed
interior point of the limiting hull. The support distances
$N\cdot(Y-O)$ are bounded below. On its ray write the
actual boundary point as $Y+\rho(Y-O)$. A common
interior ball gives $\rho=O(\zeta)$. Radial integration
and the fan first variation give
\begin{equation}\label{rad}
 {\mathcal V}(X,z)-S(X)
 =6\int \big(\rho N\cdot(Y-O)-\alpha N\cdot g(t)\big)\,dA
                                      +O(\zeta^2+\eta\zeta).
\end{equation}
Indeed the radial Jacobian at displacement $\rho$ has
factor $(1+\rho)^2$. The linear integral is the signed
fan derivative since the displacement is barycentric
on every triangle. The signed quadratic remainder is
$O(\eta\zeta)$.

\section{Control at the apex}
Consider the lower fan near zero. The other follows
by reversing height and reflecting the second coordinate.
For a mesh interval $[a,b]$ with $a>0$, $a<\sigma$ and
$t\in(a,b)$, $a,b,t$ are comparable. We need
\begin{align}
 |n_e|&\asymp t^2,\label{size}\\
 N\cdot R(s)&\le -c_1 s(s-t)^2
     \quad\text{at knots }0\le s\le s_0,\quad s\ne a,b .
                                                        \label{sep}
\end{align}
Here $s_0$ is a fixed small constant. At knots $s\ge s_0$
there is uniform strict separation for sufficiently small
$\sigma$ by the limiting supporting plane at zero,
using $\sin s<s$. The estimates are uniform even when
$\eta$ is much smaller than $h$.

For details project to $Q_i=R_{\rm hor}(t_i)/R_3(t_i)$
for $i\ge1$. These are weighted prefix averages of the
velocity points just considered, with weights the
height increments comparable to $h$. On a fixed short
initial interval the velocity polygon is a graph over
the negative first axis with successive abscissa
increments comparable to $h$ and successive slope
increments of a fixed sign and magnitude comparable to
$h$. Thus the abscissa increments of $Q_i$ are also
comparable to $h$, by subtracting the preceding weighted
mean from the new point. The distance in the horizontal
plane from $Q_i$ to the next velocity point is comparable
to $t_i$, giving \eqref{size} by the cross product.
The absolute two-dimensional determinant of consecutive
differences of $Q_{i-1},Q_i,Q_{i+1}$ is bounded below
by a constant times $h^3$ for $i\ge2$. Indeed its
numerator in homogeneous coordinates is the sum of
determinants of the earlier steps with steps $i-1,i$.
For step $j<i-1$ the velocity triangle has doubled area
at least $c_2(i-1-j)^2h^3$, by summing the slope
increments against the abscissa increments from $j$
to $i-1$ and multiplying by the last abscissa step.
Multiply by three height increments and sum, then
divide by the product of the three prefix heights,
comparable to $i^3 h^3$. Hence the prefix graph has
successive slope changes at least a constant times $h$
in absolute value and all of one sign. Summing those
changes gives separation from an edge line at any
other knot by at least a constant times the squared
distance in time to $t$ (use mesh comparability at
neighboring knots). The horizontal part of $N$ is
bounded below since its plane contains a vector with
bounded slope over height. Multiplication by the knot
height proves \eqref{sep}.

We now bound the integrand of \eqref{rad} above by
\begin{equation}\label{apex}
                  C\big(\eta^2/t^2+m(t)^2/t\big).
\end{equation}
First tilt the functional by a vertical component to
make it vanish at $(R+g)(t)$, a change $O(m(t))$.
For $s<t/2$ at knots outside the edge, the added error
is $O(\eta\sqrt{s})$, using $|g(t)|\le3\eta\sqrt t$
and $|g(s)|\le3\eta\sqrt s$. Against the loss $c s t^2$
this costs at most $C\eta^2/t^2$. For $s\ge t/2$ up
to $s_0$ the added error is at most $C m(t)|s-t|$
by subtraction at $t$, costing $C m(t)^2/t$ by
\eqref{sep}. The knots $a,b$ themselves have no loss.
Their errors are at most $C m(t)t$, which suffices
if $m(t)\ge c_3 t^2$ for any fixed small $c_3>0$.

Otherwise, use the functional vanishing on the entire
actual edge and the apex. Here is a direct estimate
in the projected plane. Write $Q(s)=R_{\rm hor}(s)/R_3(s)$
and let $\widetilde Q$ denote its perturbed version.
On $[a,b]$ their difference has size $O(m(t))$ and
Lipschitz constant $O(m(t)/t)$ by the quotient rule
since $g'$ is constant there. Thus the unit edge normal
in the projection changes by $O(m(t)/t)$ and we can
lift it with the original horizontal norm to a
functional $N_*$ differing from $N$ by $O(m(t)/t)$.
For $s\ge t/2$ up to $s_0$, the difference
$(\widetilde Q-Q)(s)-(\widetilde Q-Q)(t)$ is
$O(m(t)|s-t|/t)$ by subtracting quotients, using
$|g(s)-g(t)|\le m(t)|s-t|$ and the uniformly bounded
Lipschitz constant of $Q$ on the short interval.
The latter follows from the prefix graph estimates,
with constant projection on the first interval.
Subtracting the projected support value at $t$, the
new error after lifting is at most $Cs m(t)|s-t|/t$.
Against $c s(s-t)^2$ this costs at most $C m(t)^2/t$
when $s\le2t$. For $s>2t$ it is absorbed by choosing
$c_3$ small. For $0<s<t/2$ the projected change at $s$
is $O(\eta/\sqrt s)$ and the tilt times
$|Q(s)-Q(t)|$ is $O(m(t))$. After lifting, the latter
is absorbed by the loss, and the former again costs
$C\eta^2/t^2$. In both tilt cases the distant knots
retain strict separation.

Denote the chosen functional in either case by $N_*$.
It vanishes at $(R+g)(t)$, so on the actual radial
point its value is
$\rho N_*\cdot(Y-O)-\alpha N_*\cdot g(t)$.
Its maximum is bounded by \eqref{apex} since it
suffices to test knots. Dividing by the positive
$N_*\cdot(Y-O)$ and comparing with $N$ costs at most
$C|g(t)|m(t)/t\le C m(t)^2$ in the linear term.
This proves \eqref{apex}. With \eqref{size} the
integrated cost at either apex is $O(\sigma\eta^2)$.

\section{Changing rays away from the apex}
On either fan with distance in time from its own apex
at least $\sigma$, compare to the perturbed fan point
\[
 Y_* =Y+\rho_*(Y-O)
      =e+\alpha_*\big((R+g)(t_*)-e\big)
\]
on the same ray, allowing $\alpha_*>1$. We record the
piecewise linear details of the change of variables in
\cite[Section 5]{Local}. Setting $\rho_*=\alpha z_*$,
$\alpha_*=\alpha(1+l)$ and dividing by $\alpha$ gives
a local system for $z_*,l,t_*-t$ with limiting columns
$Y-O,-(R(t)-e),-R'(t)$ up to signs. Its determinant
stays bounded away from zero in this range, uniformly
down to $\alpha=0$. The limiting smooth fan has this
property since the support distances stay positive and
the cross product is nonzero. On a sufficiently small
fixed ball the piecewise derivatives differ from the
frozen smooth matrix by an arbitrarily small amount,
since the polygonal derivatives converge uniformly off
knots. Multiplication by the frozen inverse and contraction
therefore give
\[
               |z_*|+|l|+|t_*-t|\le C_\sigma |g(t)|.
\]
One can extend the last edge for the local argument:
the small Lipschitz norm and endpoint vanishing of $g$
keep $t_*$ inside the interval. The equations after
division contain $\alpha$ only in $Y-O$. Subtracting
at nearby base parameters, or differentiating on the
smooth pieces, shows the displacement map has Lipschitz
constant $o(1)$: the two tangent matrices at $t,t_*$
differ uniformly by $o(1)$, and the other residual
terms contain $z_*$ or $l$. This estimate also holds
across edges by integrating the piecewise derivatives
or by Lipschitz subtraction against the smooth limiting
map. Thus the parameter change is injective on the
rectangle with Jacobian $1+o(1)$ almost everywhere.
Surface areas change by $1+o(1)$ since
$\alpha_*/\alpha=1+o(1)$.

The integral of
$\rho_* N\cdot(Y-O)-\alpha N\cdot g(t)$ is negligible
in the sense of \eqref{err}. Indeed take the scalar
product of the equation with $N$. The error is bounded
by $C_\sigma\alpha$ times
\[
 |g(t)|^2+m(t)|g(t)|
  +\zeta\, |D R'|([t-C_\sigma\zeta,t+C_\sigma\zeta]),
\]
where $|D R'|$ is the variation measure of the polygonal
velocity. The last term bounds the remainder of the
linear expansion across knots. Its integral is
$O_\sigma(\zeta^2)$ by Fubini since the total variation
is bounded. This leaves only the positive radial excess
$\rho-\rho_*$ to estimate. A supporting inequality with
normal $L$ at slack $D_*$ on $Y_*$ gives the bound
\[
  (\rho-\rho_*)_+ N\cdot(Y-O)
           \le D_*\,\frac{N\cdot(Y-O)}{L\cdot(Y-O)}
\]
when the denominator is positive.

\section{Discrete envelopes in the middle}
Write $\ell=t$ or $T-t$ for the limiting height distance
to the apex and $q=P/\ell$. On $\sigma\le t\le T-\sigma$
the projections of the reference and actual fans are
polygonal traces, obtained by dividing horizontal
coordinates by actual height distances to the apex.
On short charts over the limiting tangent direction
they are graphs with inward vertical coordinate.
The reference graph slopes have consecutive increases
at least
\[
     (K-o(1))(\Delta x_{i-1}+\Delta x_i)/2,\qquad
                K=\det(q',q'')/|q'|^3
\]
on a shrinking chart aligned with its initial tangent,
where $K$ is evaluated there and $\Delta x_i$ are
actual abscissa steps. To verify this, the reference
projected knots differ from smooth samples of
$(P+\eta G_{\rm hor})/(\ell\pm\eta G_3)$ by $O_\sigma(h^2)$
with successive differences of these errors
$O_{\sigma,G}(h^3)$ by the angular increments. Hence
the secant slopes differ by $O_{\sigma,G}(h^2)$.
Taylor expansion of the smooth samples gives the
claim since abscissa steps are comparable to $h$
and actual to reference step ratios tend uniformly to
one. Here $\det(q',q'')=(\ell-\ell'\sin t)/\ell^3>0$.

Take the lower convex envelope of the actual graph.
Its supporting lines at the indicated parameters
support the entire projected path. Indeed the limiting
trace has a strictly supporting tangent there by
\cite[Section 3]{Local}, and the projections converge
uniformly including at the apex by derivative convergence.
Local slopes tend uniformly to the limiting tangent
slopes on smaller charts, since the graphs converge
with their piecewise slopes and the limiting curvature
is positive. Thus the local lines separate all portions
outside a larger chart. A finite cover suffices.
All gaps shrink uniformly and may be taken in full,
between successive contact vertices of the projected
hull, in $[\sigma/2,T-\sigma/2]$. Take the tangent
at the start of each gap as abscissa direction.

On that gap let $a$ be an auxiliary polygonal graph
on the \emph{actual} abscissa partition with the
\emph{reference} slopes on corresponding edges. If
the actual graph is $L_0+D$ with $L_0$ the envelope
chord and $D\ge0$, then
\[
 (K-o(1))\int D
 \le\int D\,da'=-\int D'a'
 \le\tfrac14\int|(L_0+D)'-a'|^2 .
\]
The first inequality is the exact trapezoid rule for
$D$ against the lower bounds on the slope jumps.
For the last subtract $\int D'L_0'=0$ and complete
the square. The use of corresponding slopes removes
any error depending on $h$ alone.

For clarity put $g=(g_{\rm hor},g_3)$ and define
$Z=g_{\rm hor}'-U g_3'$. Subtracting projected slopes
on corresponding edges gives, up to the choice of sign,
\[
  (L_0+D)'-a'
     =\frac{\det(q',Z)}{\ell |q'|^2}
                +O_\sigma(|g|)+o_{\sigma,G}(1)|g'|.
\]
In fact the projection derivative changes to first
order in velocities by
$(g_{\rm hor}'-\ell' q g_3')/\ell$ up to position
errors. Since $U-\ell'q=\ell q'$, its determinant
against $q'$ has the asserted form. The abscissa
derivative is $|q'|+o(1)$.

Lift the supporting line at the projected point of
$t_*$ to a plane through $e$. With horizontal normal
of length one its slack at $Y_*$ is bounded by
$\alpha_* (\ell(t_*)+o(1)) D$. The lifted normal tends
to $N$ divided by the norm of its horizontal part.
The horizontal component of the limiting cross product
has norm $\ell^2|q'|$. Thus the radial bound after
changing variables and integrating $6\alpha_*^2$ up
to $1+o(1)$ is at most
$(2+o(1))\int\ell^3|q'|D\,dt_*$ per fan. Freezing
the continuous factors on each gap and using the
trapezoid estimate gives, up to \eqref{err},
\[
  \frac12\int_{\sigma/2}^{T-\sigma/2}
              \ell\,\frac{\det(q',Z)^2}{\det(q',q'')}\,dt .
\]
For $Z=uU+vW_0$, put $p=t-\sin t$, $q_*=T-p$ and
$c=1-\cos t$. Summing the two integrands before the
factor $1/2$ gives
\[
 \frac{(pv-cu)^2}{p}+\frac{(q_*v+cu)^2}{q_*}
                 \le T(v^2+u^2/2),
\]
since $pq_*\ge2c^2$ by symmetry and differentiation
on $[0,\pi]$ (the derivative of the difference is
$c(T-2t-2\sin t)$). Hence the middle cost is bounded by
\begin{equation}\label{middle}
 \frac{3T}{4}\int_{\sigma/2}^{T-\sigma/2}
                  (|g_{\rm hor}'|^2+g_3'^2/2)
\end{equation}
up to \eqref{err}, using
$(U\cdot g_{\rm hor}'-g_3')^2/3
 \le(U\cdot g_{\rm hor}')^2+g_3'^2/2$.

\section{Profiles at the chord}
It remains to treat the fan from the upper end at
$t<\sigma$ and the fan from the lower end at $T-t<\sigma$.
Write the actual curve as $(x,y,z)$, and put
$\beta=z/T$, $\alpha_0=1-\beta$. Form two polygonal
graphs from its ends,
\[
 A_0(y/\alpha_0)=x/\alpha_0,\qquad
 A_1(-y/\beta)=x/\beta ,
\]
respectively. In time measured from the corresponding
end the abscissa derivatives are $1+O(\sigma)+o(1)$.
Use each graph from zero to the first knot at or beyond
abscissa $8\sigma$. Write $C_i$ for their least concave
majorants. At fixed height $z$ set
\[
 Z(y,z)=\max_{\alpha_0 s-\beta t=y}
                     (\alpha_0 C_0(s)+\beta C_1(t)),
 \qquad
 Z_0(y,z)=
 \begin{cases}
 \alpha_0 A_0(y/\alpha_0)& y\ge0,\\
 \beta A_1(-y/\beta)&y<0 .
 \end{cases}
\]
The maximum uses the two graph domains and $0<z<T$.
The two patches of $Y_*$ lie on $x=Z_0$ with the
nonzero abscissa at most $(1+O(\sigma)+o(1))\sigma$.
Indeed the change of parameters preserves distance
to the nearer end up to a factor $1+o(1)$, by endpoint
vanishing and small Lipschitz norm. The height stays
inside since $|\rho_*|\le C_\sigma\alpha|g(t)|$
and $|g(t)|=o(1)\min(t,T-t)$. Projection onto $(y,z)$
is injective on each patch by the graph coordinates
and the two images have disjoint interiors.

As in \cite[Section 7]{Local}, a plane through
$(Z(y,z),y,z)$ supports the upper bound for the actual
hull in the $x$ direction at these base points.
Here are details for the polygons. Starting with one
abscissa zero, increase both weighted abscissae equally
until marginal gain becomes nonpositive. Supporting
slopes $p,-p$ then exist for the two majorants with
$|p|\le2\sigma$. Indeed their slopes at abscissa $s$
are $-s+O(\sigma^2)+o(1)$ on the open intervals with
the same bound for adjacent edge slopes at knots.
This follows from convergence of the piecewise slopes
to those of the strictly concave limiting graphs and
shrinking of majorant gaps. Thus if movement is needed
it stops with both abscissae less than $2\sigma$.
At the initial point one uses a one-sided support
at zero. With $M_i=\max_s(A_i(s)-(-1)^i p s)\ge0$
the inequality $x\le py+\alpha_0 M_0+\beta M_1$
holds on both end arcs. On the intervening arc
$x-py\le0$ since the limiting curve satisfies
$1-\cos t>2\sigma|\sin t|$ for distances at least
$6\sigma$ from both ends, for sufficiently small
$\sigma$. The plane has the desired equality by
the maximizing pair and concave duality for polygons.

Both the plane normal with first component one and
the fan unit normals are within $O(\sigma)+o(1)$ of
the first axis. The radial comparison and projection
onto $(y,z)$ therefore bound the cost by
\[
 (1+O(\sigma)+o(1))\,6\int_0^T\int (Z-Z_0)\,dy\,dz
\]
over the full feasible domains by nonnegativity.
Writing $D_i=C_i-A_i$, the expression after the
parenthesis equals
\begin{equation}\label{mixed}
 2T\sum_i\int D_i+
             T\iint(C_0'(s)+C_1'(t))_+\,ds\,dt .
\end{equation}
Indeed the first term uses $\int_0^T\alpha_0^2 dz
=\int_0^T\beta^2 dz=T/3$. The gain from moving the
weighted abscissae is the integral of the positive
part of the sum of slopes by concavity. The Jacobian
from $s,t$ to $y$ and the common increment is
$\alpha_0\beta$ on both halves, giving the second term.

Define $B_i$ on the actual abscissa knots using the
reference profile slopes on corresponding edges and
starting at zero. For $k=1-C\sigma>0$ its downward
slope jumps dominate $k$ times half the sum of the
adjacent abscissa lengths. Moreover on each interval
of midpoint $\bar s$,
\[
                             B_i'\le-k\bar s .
\]
The jump assertion follows by exactly the secant
calculation in the middle, since these smooth limiting
profiles have second derivative $-1+O(\sigma)$ and
the reference field vanishes near the ends. For the
first edge the reference slope is
$-\tan((\theta_1-\theta_0)/2)$ or its last-edge
counterpart, whereas the actual first abscissa step
is $(1+o(1))$ times that angular increment. This proves
the initial bound and summation gives the rest.

Put $a_i=A_i-B_i$, $b_i=C_i-B_i$. On each gap the
trapezoid argument, now with signs reversed, gives
$4k\int D_i\le\int(a_i')^2$. Also
\[
 \int(a_i')^2=\int(b_i')^2+\int(D_i')^2
                        +2\int D_i\,d(-B_i')
       \ge\int(b_i')^2+2k\int D_i ,
\]
since $C_i$ is affine on gaps. In the mixed integral
use
\[
 (C_0'+C_1')_+
   \le (b_0'(s)-k\bar t)_++(b_1'(t)-k\bar s)_+ .
\]
For each fixed first variable the integral of the
first term does not increase when replacing the running
variable $t$ by its interval midpoint in the integrand
$(b_0'(s)-kt)_+$, by convexity. Hence it is at most
$(b_0'(s))^2/(2k)$, and similarly for the other term.
Together the bounds give at most
$3T\sum_i\int(a_i')^2/(4k)$ in \eqref{mixed}.
Subtracting the two corresponding profile slopes
using the quotient rule gives
\[
 |a_i'|\le |g_1'|+O(\sigma)|g'|+O(|g|)+o(1)|g'|
\]
at the actual parameter, since $x,y=O(\sigma)$ there
and the reference slope is $O(\sigma)$. Thus this
cost is bounded by
\[
       \frac{3T}{4}\int_{\min(t,T-t)\le10\sigma}|g_1'|^2
                         +O(\sigma\eta^2)
\]
up to \eqref{err}.

\section{Conclusion}
Add this estimate to \eqref{middle} and the two apex
bounds. The overlap costs at most a constant times
$\int_{\sigma/2\le\min(t,T-t)\le10\sigma}|g'|^2$.
Divide by $T\eta^2$, take the upper limit and approximate
$F$ by $G$ in $H^1_0$. Since $I_hG\to G$ in $H^1$,
the overlap is bounded in these limits by a constant
times the mass of that closed set under
$\nu+|F'|^2dt$. This tends to zero with $\sigma$, even
for endpoint atoms. The other errors vanish by
\eqref{err} or the factor $\sigma$. This proves
\eqref{goal}, hence Theorem~\ref{result}.

The file \texttt{Item20MeshHelix.lean} checks scalar
inequalities for velocity, discrete envelopes, the
apex estimates and the final coercivity argument.
The mesh geometry, limit passages and local rigidity
theorem are written arguments.

\end{document}